\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{Unlabeled posets and finite topologies on 18 points}
\newcommand{\myname}{Abbas Haider Qasim}
\newcommand{\myaffiliation}{Student of Mathematics and Computer Applications, Al-Nahrain University, Baghdad, Iraq}
\author{\myname\thanks{Email: \texttt{abbiy506@gmail.com}. ORCID: 0009-0007-9019-3828.}\\[2pt] \small\myaffiliation}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compute the number of partially ordered sets on 18 points up to isomorphism, which is 40920001558431702575, and the number of topologies on 18 points up to homeomorphism, which is 47914884250640294138. The largest values we could find in the literature are those for 17 points, obtained by Guillochon in November 2026 from Burnside's lemma and the numbers of labeled posets. We also start from Burnside's lemma. The new ingredient is a deletion rule that removes a whole orbit of a permutation from the set of undecided comparisons of an invariant partial order. With it, the 286 cycle types of 18 points that do not reduce to labeled counts are evaluated in about half an hour on a laptop. All these counts were computed twice, with different sequences of deletions. The deletion rule and the final summation are verified in Lean 4.
\end{abstract}

\section{Introduction}
Let $a(n)$ be the number of partially ordered sets (posets) with $n$ elements up to isomorphism, and let $t(n)$ be the number of topologies on $n$ points up to homeomorphism. These are the sequences A000112 and A001930 of \cite{OEIS}. A finite topology is the same thing as a preorder, and $T_0$ topologies correspond to partial orders, so $a(n)$ also counts the homeomorphism classes of $T_0$ spaces with $n$ points.

Brinkmann and McKay generated the posets on up to 16 points one representative at a time \cite{BM02} and obtained the corresponding numbers of topologies \cite{BM05}. This approach cannot be continued much further, since the numbers themselves are too large. In November 2026 Guillochon \cite{Gui} found $a(17)$ and $t(17)$ by Burnside's lemma. The main term there is the number $P(17)$ of partial orders on 17 labeled points, and the rest comes from permutations with interacting cycles, treated by sweeps over smaller posets and by special statistics. He notes that $a(18)$ would need such statistics on 16 points.

\begin{theorem}\label{main}
We have
\begin{align*}
a(18)&=40920001558431702575,\\
t(18)&=47914884250640294138 .
\end{align*}
The numbers of connected posets and of connected topologies on 18 points, up to isomorphism, are $40537190780317316864$ and $47445712920233042438$.
\end{theorem}

The proof is computer assisted. What is used from the literature are the numbers $P(1),\dots,P(18)$ of labeled posets \cite{BM02}, sequence A001035 of \cite{OEIS}. What is new is the evaluation of the remaining terms. In \cite{Li} Li counted labeled posets by deleting one point at a time from a graph of undecided comparisons. We extend this rule to orders invariant under a permutation $g$, deleting an orbit of $g$ at a time (Proposition \ref{del}).

\section{Burnside's lemma}
For a permutation $g$ of $[n]=\{1,\dots,n\}$ let $\mathrm{fix}(g)$ be the number of partial orders on $[n]$ invariant under $g$. It depends only on the cycle type $\lambda$ of $g$. If $\lambda$ has $m_i$ cycles of length $i$, put $z_\lambda=\prod_ii^{m_i}m_i!$. Burnside's lemma gives
\begin{equation}\label{burn}
a(n)=\sum_{\lambda\vdash n}\frac{\mathrm{fix}(\lambda)}{z_\lambda}.
\end{equation}

A preorder is a partial order on its classes of equivalent points together with the sizes of the classes. A pair consisting of a partial order on $[k]$ and a list of positive sizes is invariant under $g$ if the order is and the sizes are constant on the cycles of $g$. Hence, as in \cite{Gui},
\begin{equation}\label{top}
t(n)=\sum_{k=1}^n t(n,k),\qquad t(n,k)=\sum_{\lambda\vdash k}\frac{\mathrm{fix}(\lambda)}{z_\lambda}\,[x^n]\prod_{l\in\lambda}\frac{x^l}{1-x^l},
\end{equation}
where $t(n,k)$ counts the topologies with $k$ classes of indistinguishable points. The connected numbers follow from $a$ and $t$ by the inverse Euler transform.

\begin{lemma}\label{anti}
In an order invariant under $g$ every cycle of $g$ is an antichain.
\end{lemma}
\begin{proof}
If $x<g^kx$, then $g^{ik}x<g^{(i+1)k}x$ for all $i$, and $x<g^kx<g^{2k}x<\dots<g^{lk}x=x$, where $l$ is the length of the cycle.
\end{proof}

Call a cycle of length greater than $1$ interacting if its length has a common factor with the length of another cycle.

\begin{lemma}[Guillochon \cite{Gui}]\label{cop}
Let $C$ and $C'$ be cycles of $g$ of lengths $l$ and $l'$, and let $d=\gcd(l,l')$. With $C=\{x_s\}$, $C'=\{y_t\}$, $gx_s=x_{s+1}$ and $gy_t=y_{t+1}$, whether $x_s<y_t$ holds in an invariant order depends only on $t-s$ modulo $d$. If $g$ has $r$ cycles and none is interacting, then $\mathrm{fix}(g)=P(r)$. In general $\mathrm{fix}(g)$ does not change when a cycle that is not interacting is replaced by a fixed point.
\end{lemma}
\begin{proof}
The orbits of $g$ on $C\times C'$ are the sets of pairs with a given value of $t-s$ modulo $d$. If $d=1$, then either all points of $C$ are below all points of $C'$ or none is. So the relations of a cycle that is not interacting to all other cycles are those of a single point, and transitivity through it gives the same conditions.
\end{proof}

For $n=18$ there are $385$ cycle types. After removing the cycles that are not interacting, $286$ different problems with interacting cycles remain. They contribute $0.46$ per cent of the sum \eqref{burn}; the rest is given by the numbers $P(r)$.

\section{Deleting an orbit}
Let $V$ be a finite set with a permutation $g$. Let $S$ be a reflexive transitive relation on $V$ and $F$ an irreflexive relation, both invariant under $g$, with
\begin{equation}\label{abs}
SFS\subseteq F\subseteq S .
\end{equation}
The product is composition of relations. We count the strict partial orders $X$ on $V$ that are invariant under $g$ and satisfy $F\subseteq X\subseteq S$. So the pairs in $F$ are forced and those outside $S$ are excluded. Initially $S=V\times V$ and $F=\varnothing$.

Let $O$ be a cycle of $g$. For an invariant order $X$ and $o\in O$ let $D_o$ and $U_o$ be the sets of points $v\notin O$ with $v<o$ and with $o<v$. The families $D=(D_o)$ and $U=(U_o)$ satisfy
\begin{enumerate}
\item[(i)] $D_{go}=gD_o$ and $U_{go}=gU_o$;
\item[(ii)] $D_o$ contains all $v\notin O$ with $(v,o)\in F$, and all its elements satisfy $(v,o)\in S$; similarly $U_o$ contains all $v\notin O$ with $(o,v)\in F$, and all its elements satisfy $(o,v)\in S$;
\item[(iii)] $D_o\cap U_p=\varnothing$ for all $o,p\in O$.
\end{enumerate}
The third property holds because $p<v<o$ would contradict Lemma \ref{anti}. Given such families, define relations on $V\setminus O$ by
\begin{align*}
S'&=\{(a,b)\in S:\ b\in D_o\Rightarrow a\in D_o\ \text{ and }\ a\in U_o\Rightarrow b\in U_o\ \text{ for all } o\in O\},\\
F'&=F|_{V\setminus O}\ \cup\bigcup_{o\in O}D_o\times U_o .
\end{align*}

\begin{proposition}\label{del}
The relations $S'$ and $F'$ are invariant under $g$, $S'$ is reflexive and transitive, $F'$ is irreflexive, and $S'F'S'\subseteq F'\subseteq S'$. The invariant orders $X$ with $F\subseteq X\subseteq S$ in which $O$ has the position $(D,U)$ correspond to the invariant orders $X'$ on $V\setminus O$ with $F'\subseteq X'\subseteq S'$. Consequently the number of orders for $(V,S,F)$ is the sum, over all families with (i)--(iii), of the numbers for $(V\setminus O,S',F')$.
\end{proposition}
\begin{proof}
Invariance, reflexivity and transitivity are clear. By (iii) with $p=o$, $F'$ is irreflexive. If $(a,b)\in S'$, $b\in D_o$, $c\in U_o$ and $(c,e)\in S'$, then $a\in D_o$ and $e\in U_o$ by the definition of $S'$; with \eqref{abs} this gives $S'F'S'\subseteq F'$. To see $F'\subseteq S'$, first let $(a,b)\in F$. If $b\in D_o$, then $(b,o)\in S$, so $(a,o)\in FS\subseteq F$ and $a\in D_o$ by (ii). The condition for $U_o$ is dual. Now let $a\in D_o$ and $b\in U_o$. Then $(a,b)\in S$ because $(a,o),(o,b)\in S$. For $p\in O$, neither $b\in D_p$ nor $a\in U_p$ is possible by (iii), so both implications hold.

Let $X$ be an order as in the statement and $X'$ its restriction to $V\setminus O$. If $a\in D_o$ and $b\in U_o$, then $a<o<b$, so $F'\subseteq X'$. If $a<b$ and $b\in D_o$, then $a<b<o$ and $a\in D_o$; dually for $U_o$. So $X'\subseteq S'$.

Conversely let $X'$ be given, and let $X$ be the union of $X'$ with all pairs $(v,o)$, $v\in D_o$, and $(o,v)$, $v\in U_o$. It is irreflexive and invariant. For transitivity consider two consecutive pairs. If no point is in $O$, use $X'$. If the middle point is in $O$, the outer pair is in $F'\subseteq X'$. If the first or the last point only is in $O$, use $X'\subseteq S'$. If both the first and the last point are in $O$, we have $o<v<p$ with $v\in U_o\cap D_p$, which (iii) excludes. By (ii) we have $X\subseteq S$. A pair of $F$ with exactly one point in $O$ is in $X$ by (ii), and a pair of $F$ outside $O$ is in $F'\subseteq X'$. A pair of $F$ cannot have both points in $O$: if $(o,g^ko)\in F$, then by invariance and $FF\subseteq F$ also $(o,o)\in F$. So $F\subseteq X$. The two constructions are inverse to each other.
\end{proof}

When $g$ is the identity, this is Li's rule for a single point.

\paragraph{Undecided comparisons.} For fixed $V$ and $g$, the number of orders depends only on the set $R=S\setminus F$ of undecided pairs with distinct entries. Indeed $X=F\cup Y$ with $Y\subseteq R$ is transitive if and only if whenever $(i,j),(j,k)\in Y$ and $(i,k)\in R$, also $(i,k)\in Y$, provided that $Y$ does not contain both $(i,j)$ and $(j,i)$; if one of the two pairs is in $F$, then $(i,k)\in F$ by \eqref{abs}. So the program stores $R$ only. Let $L_o$ and $M_o$ be the sets of $v\notin O$ with $(v,o)\in R$ and with $(o,v)\in R$. After a deletion, a pair $(a,b)\in R$ outside $O$ stays undecided unless for some $o\in O$
\[
(a\in D_o,\ b\in U_o)\quad\text{or}\quad(b\in D_o,\ a\in L_o\setminus D_o)\quad\text{or}\quad(a\in U_o,\ b\in M_o\setminus U_o).
\]
In the first case the pair is in $F'$, in the others it is not in $S'$. Replacing $D_o$ and $U_o$ by their undecided parts changes nothing here, since a point with a forced comparison to $o$ cannot occur in such a pair unless the pair itself is decided already.

\section{Computation}
By Lemma \ref{cop} the undecided comparisons between two cycles are a subset of the residues modulo $d$. For a cycle $O$ that is deleted, every other cycle is either incomparable with $O$, or below $O$ with a nonempty set of residues, or above $O$ with a nonempty set of residues; by (iii) these cases exclude each other. Cycles of the same length with the same undecided comparisons to all others are interchangeable, so the program stores them together with their number and distributes them over the possible positions with multinomial coefficients.

A state is split into its connected parts, whose counts are multiplied. Each part is brought to a standard form, in which the starting points of the cycles are chosen to make the residue sets small, and its count is stored in a table. When only fixed points are left, the problem is one of labeled orders between two relations. These are counted by the program of \cite{Qas}, which uses the same rule for single points, the rotation of cuts of Li \cite{Li}, and a product decomposition.

All counts are $128$-bit integers with overflow detection. States are identified by hash values of at least $120$ bits, so the program assumes that no two different states share a hash value. In the first run about $2.1\cdot10^7$ states were stored for the last $168$ cycle types, and the heuristic probability of a collision is below $10^{-20}$. This run took $31$ minutes with eight threads on a laptop (Intel Core i5-13420H) and used one gibibyte for the table.

\begin{table}[ht]\centering
\begin{tabular}{rrr}\toprule
$n$ & $a(n)$ & $t(n)$\\\midrule
14&1338193159771&1856792610995\\
15&68275077901156&89847422244493\\
16&4483130665195087&5637294117525695\\
17&378180373015320248&457507251208437773\\
18&40920001558431702575&47914884250640294138\\
\bottomrule\end{tabular}
\caption{Unlabeled posets and topologies. The values for $n\le17$ were known.}\label{tab}
\end{table}

\begin{table}[ht]\centering\small
\begin{tabular}{rr}\toprule
$k$ & $t(18,k)$\\\midrule
1&1\\
2&26\\
3&443\\
4&6521\\
5&89803\\
6&1214901\\
7&16557981\\
8&230943594\\
9&3322796918\\
10&49447501612\\
11&759237352835\\
12&11937107400193\\
13&189526020130304\\
14&2970952592200100\\
15&44353002628883735\\
16&593611732270630710\\
17&6353744729332881886\\
18&40920001558431702575\\
\bottomrule\end{tabular}
\caption{Topologies on $18$ points, up to homeomorphism, with $k$ classes of indistinguishable points.}\label{tk}
\end{table}

\section{Checks}
\begin{itemize}
\item The programs reproduce $a(n)$ and $t(n)$ for all $n\le17$ from the fixed counts. The sums \eqref{burn} are integers. A wrong count for a single cycle type $\lambda$ would go unnoticed for $n=18$ only if the error were a multiple of $z_\lambda$, which is $154828800$ for the type with five $2$-cycles and eight fixed points.
\item All $644$ different counts with interacting cycles for sizes up to $18$ were computed a second time, and every one agrees with the first run. For $641$ of them we used a second version of the program. It may delete fixed points before longer cycles, does not identify a state with its reverse, and uses other hash functions and another rule for the choice of the next point or cycle, so it passes through different states. This version is slow when there are many fixed points. The types with two, three and four $2$-cycles and $14$, $12$ and $10$ fixed points were therefore repeated with a third version, which differs from the first in the same respects except that longer cycles are deleted before fixed points. The versions share parts of their code.
\item For sizes $4$, $5$ and $6$ the counts for all types with interacting cycles were compared with a listing of all labeled posets.
\item Guillochon \cite{Gui} expresses the counts for two and three interacting $2$-cycles by numbers of labeled posets with prescribed covering relations, and gives these numbers. With $r$ cycles in all, our counts agree with his for two $2$-cycles and $r=13,14,15$, and for three $2$-cycles and $r=13,14$. They also agree with his two counts for four $2$-cycles with $r=13$ and five $2$-cycles with $r=12$.
\item For two $2$-cycles and $14$ fixed points his formula is $P(16)+4K(16)$, where $K(16)$ is the number of posets on $[16]$ in which $1$ is covered by $2$. A separate program, which deletes single points only, gives $K(16)=9914396564199314043565794589$, in agreement with the count used here.
\end{itemize}

\section{Verification in Lean}
Two files for Lean 4 (version 4.33.1), which use only its core library, accompany this paper.

The file \texttt{Deletion.lean} proves Lemma \ref{anti} and the statements behind Proposition \ref{del}: restriction, extension, invariance of the extended order, and $S'F'S'\subseteq F'\subseteq S'$. These hold for arbitrary, also infinite, sets.

The file \texttt{Certificate.lean} contains the fixed counts for all cycle types of sizes $1$ to $18$. The Lean kernel checks that the lists of cycle types are complete, that the types without interacting cycles carry the value $P(r)$, that the class sizes add up to $k!$, and that the sums \eqref{burn} and \eqref{top} have the stated values. For sizes $3$ and $4$ it also computes all fixed counts from the definition of a partial order.

The fixed counts of the interacting types for larger sizes and the numbers $P(r)$ enter as data. The correctness of the C programs is not verified formally, and the bijection of Proposition \ref{del} is not stated in Lean as an equality of cardinalities.

\section*{Use of artificial intelligence}
The programs, the Lean files and the text were written with Claude (Claude Opus 5.6, Anthropic), which also proposed the extension of the deletion rule to orbits and carried out the literature search and the computations under the direction of the author. The author takes full responsibility for the content.

\section*{Data and code}
The folder \texttt{anc} contains the tables of all fixed counts from both runs and the scripts for the summations and the comparisons: \texttt{burnside.py} for \eqref{burn}, \texttt{topologies.py} for \eqref{top} and the connected numbers, and \texttt{checks.py} for the comparisons in Section 5. The programs in C and the two Lean files are available from the author on request.

\end{document}